\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Rényi transition and the zero-error gap for binary adder channels},
 pdfauthor={Obinna Okechukwu},pdfsubject={Entropy inequalities for sums of independent binary random vectors},
 pdfkeywords={Rényi entropy, binary adder channel, zero-error capacity, list decoding}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathsf H}
\newcommand{\KL}[2]{D(#1\Vert #2)}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\half}{\tfrac12}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\Ber}{Ber}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\artanh}{arctanh}
\DeclareMathOperator{\TC}{TC}
\title{The R\'enyi transition and the zero-error gap\\for binary adder channels}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle

\begin{abstract}
The entropy $h_t$ of a $\mathrm{Bin}(t,1/2)$ variable is the ordinary
sum capacity of the binary adder channel with $t$ senders. Since the
1970s it has also served as the general upper bound on the zero-error
sum capacity. The first strict improvements to the two-sender zero-error
sum-rate bound appeared in 2026. We show that for every $t\ge2$ the
zero-error sum capacity is strictly less than $h_t$. The gap is bounded below by a positive constant
independent of $t$, and it is always less than $0.562$ bits.

We deduce this from a sharp transition in R\'enyi entropy. Let $S$ be
the sum of $t$ independent binary words of length $n$, with arbitrary
dependence within each word. For every order $0\le\alpha\le1$,
independent fair bits maximize $H_\alpha(S)$. This settles the remaining
low-order range $0<\alpha<1$ of Gu's conjecture for identically
distributed words and extends to all $t$ an inequality conjectured
by Ajjanagadde and Polyanskiy for two senders. For each fixed
$\alpha>1$, the rate $H_\alpha(S)/n$ stays below $h_t$ by an amount
bounded below uniformly in $t$ and $n$. For two senders, we also show
that the optimal min-entropy rate equals the supremum of the rates
attainable with bounded lists.
\end{abstract}



\section{Introduction}

If two binary words add to the all-ones word, every choice of the first
word determines a possible second word. A code with zero error can keep
only one of these pairs. A code with small average error can afford to
keep many, provided that ambiguous outputs together have small
probability. We ask how much this distinction costs in sum rate when
$t\ge2$ senders use a common channel.

Let $X_1,\ldots,X_t$ be independent random words in $\{0,1\}^n$.
The receiver sees $S=\sum_i X_i$ in $\mathbb Z^n$. We use $\log$ to
base two, $\ln$ to base $e$, and rates in bits per channel use. Write
$B_t\sim\Bin(t,1/2)$, $p_t(k)=2^{-t}\binom tk$ and $h_t=H(B_t)$.
For a finite law $P$, put
\[
 H_\alpha(P)=\frac{\log\sum_y P(y)^\alpha}{1-\alpha},
 \qquad \Lambda_t(\alpha)=\sup_{n\ge1,\, (X_i)}\frac{H_\alpha(S)}n .
\]
We take the continuous limits at $0,1,\infty$: log support size, Shannon
entropy and $-\log\max_y P(y)$. A zero-error code consists of nonempty
sets $A_i\subseteq\{0,1\}^n$ on whose Cartesian product the sum is
injective. Its sum rate is $n^{-1}\log\prod_i |A_i|$; the supremum of
these rates is $C_0(t)$. Independent concatenation and padding by
deterministic bits show that both suprema are limits of the optima at
length $n$: a fixed block of length $m$ can be repeated
$\lfloor n/m\rfloor$ times.

\begin{theorem}[Transition]\label{main}
For every $t\ge2$ and $0\le\alpha\le1$,
$\Lambda_t(\alpha)=H_\alpha(B_t)$, with equality at every length for
independent fair bits. For each fixed $1<\alpha\le\infty$,
\[
 \inf_{t\ge2}\bigl(h_t-\Lambda_t(\alpha)\bigr)>0,\qquad
 \liminf_{t\to\infty}\bigl(h_t-\Lambda_t(\alpha)\bigr)
 \ge 0.0054(1-1/\alpha),
\]
where $1/\infty=0$.
\end{theorem}

The first inequality above order one is uniform in both the number of
senders and the block length. It cannot be uniform down to order one:
already at $t=2$, fair inputs give
$h_2-H_\alpha(B_2)\to0$ as $\alpha\downarrow1$.

\begin{corollary}[Zero error]\label{zero}
The ordinary sum capacity for vanishing average error is $h_t$, whereas
\[
 0<h_t-C_0(t)<0.562\quad(t\ge2),\qquad
 \liminf_{t\to\infty}\bigl(h_t-C_0(t)\bigr)>0.0054 .
\]
The infimum of the gap over $t\ge2$ is positive. Even with at most
$2^{o(n)}$ representations per output, the asymptotic sum rate for
fixed $t$ is at most $\Lambda_t(\infty)$.
\end{corollary}

\begin{corollary}[Identical input laws]\label{shared}
For $t\ge2$ independent copies of a binary word of length $n$, the
uniform word maximizes $H_\alpha(S)$ at every $0\le\alpha\le1$.
\end{corollary}

For two senders let $C_L^{\rm list}$ be the limit superior, as $n$
grows, of the best rate with at most $L$ pairs per output. Thus
$C_1^{\rm list}=C_0(2)$.

\begin{theorem}[Lists]\label{lists}
For two senders, $\displaystyle\Lambda_2(\infty)=
\sup_{L\in\mathbb N,\,L\ge1}C_L^{\rm list}$.
\end{theorem}

A uniform choice from each book of a zero-error code makes the output
uniform. Every entropy order gives the same rate on these inputs.
Away from codes, the orders need not give equally strong converses.

\begin{proposition}[Collision entropy]\label{collision}
We have $\Lambda_2(2)>1.42974$ and
$\displaystyle\limsup_{t\to\infty}(h_t-\Lambda_t(2))<0.170$.
\end{proposition}

\begin{proposition}[Three senders]\label{three}
For $h_3=3-\tfrac34\log3=1.81127\ldots$,
\[
 C_0(3)\le h_3-\frac{\log(4/3)}{4\cosh(\pi^2/2)}<1.810 .
\]
\end{proposition}

\paragraph{Earlier results.}
Lindstr\"om \cite{L} studied two senders. The multiple-access coding
theorem of Liao \cite{Liao}, specialized to the binary adder by Chang and
Weldon \cite[Theorem~2.1]{CW}, gives the ordinary sum capacity. We include
a direct proof. Mow \cite{Mow} answered their conjecture on an upper bound
for the ordinary binomial capacity. Chang and Weldon's asymptotic
equality is in the ratio sense \cite[Theorem~2.2 and the corollary to
Theorem~4.1]{CW}. This is consistent with a positive additive gap,
since $h_t\to\infty$.

Urbanke and Li \cite{UL} showed strict containment of the two-sender
zero-error region near its asymmetric corners. Ordentlich and
Shayevitz \cite{OS} and Austrin et al.\ \cite{AKKN} gave further
outer bounds. These results did not lower the maximum sum-rate
bound of $3/2$. Zhang \cite{Zhang} and Yu \cite{Yu} obtained explicit
two-sender zero-error sum-rate bounds strictly below $3/2$.
The issue in Theorem~\ref{main} is separation even for arbitrary input
laws, uniformly in the number of senders.

Bross and Blake \cite{BB} gave a combinatorial upper bound for
uniquely decodable codes and compared it with the ordinary sum
capacity. Their introduction describes the bound as coming close to
the capacity region boundary for long blocks. The analysis following
\cite[eqs.~(46)--(53)]{BB}, however, estimates the right-hand side of
their bound from below and explicitly leaves open whether it converges
to the ordinary capacity sum. That estimate does not establish a
strict gap. Gu \cite[\S1.2]{Gu} attributes a strict gap for three or
more senders to that article. In fact, the right-hand side of (46)
itself has exponential rate $\log(t-2+2\sqrt2)$, which exceeds $h_t$
for $t\ge3$. To see this, group the two extreme symbols into one
class, of frequency $q_0$, with frequencies $q_1,\ldots,q_{t-1}$ for
the other classes. The exponent of a single multinomial summand is
$H(q)+\min(q_0,\max_{i>0}q_i)$ up to $o(1)$ in the normalized log.
There are only polynomially many types for fixed $t$, so the
exponential rate is the maximum of this expression. By symmetry
one may use $q_1$ in place of the inner maximum when optimizing.
Averaging $q_0,q_1$ increases the objective, which then becomes
$H(q)+(q_0+q_1)/2$. The entropy variational formula gives the stated
rate, with weights $\sqrt2,\sqrt2,1,\ldots,1$. In particular the
maximizer does not have the grouped binomial frequencies: for the
latter, $q_0=2^{1-t}<\max_{i>0}q_i$ and the objective already equals
$h_t$. Thus (46) does not establish the asserted strict gap.
Balogh et al.\ \cite[eq.~(1)]{Balogh} report the entropy bound as
the best known general sum-rate bound in their 2025 revision.

The low-order inequality for two senders was conjectured by
Ajjanagadde and Polyanskiy \cite[Conjecture~1]{AP}. A proof for two senders
was recently posted by He \cite[Theorem~1]{He}; our argument is
self-contained. That proof's partial disclosure of extreme sum symbols
makes two reference inputs conditionally independent. We use a mixture
of Bernoulli laws for an arbitrary number of inputs.
Corollary~\ref{shared} gives the range $[0,1]$ of Gu's
Conjecture~5.4 \cite{Gu}. The same-law assertion at order two is due
to Polyanskiy \cite[Proposition~3.8]{Gu}. Theorem~\ref{main} compares
higher orders to $h_t$, not to $H_\alpha(B_t)$.

\paragraph{Proofs.}
Below order one the reference sum law has probabilities proportional
to $p_t(k)^\alpha$. Lift it to bits by making all arrangements of a
given count equally likely. These bits can be drawn from one coin
with a random bias. Revealing one bias at a time lets us charge the
dependence within each word to a relative entropy on the sum. The
remaining one-dimensional estimate is a variance bound for a tilted
power of the binomial coefficients (\S\ref{low}).

Above order one, a sum close to the entropy bound for many senders
couples closely to a Gaussian vector. A bounded sender cannot have
arbitrarily large linear correlation with that vector. The projections
of different senders must therefore overlap. Sampling two groups from
slightly anticorrelated Gaussians lowers the sum variance to first
order at a relative entropy cost of second order (\S\ref{many}). For
fixed $t$, a sign array replaces the Gaussian and the quantity to
lower is expected negative log binomial mass (\S\ref{fixed}).

Sections~\ref{codes} and~\ref{listsec} connect these bounds to codes.
Section~\ref{collsec} uses orthogonal signs to construct inputs with
high collision entropy. Section~\ref{threesec} exploits injectivity
directly. Only the finite residual bound and a length-fourteen example
require the exact calculations in the appendix.

\section{Entropy comparisons and the ordinary capacity}\label{pre}

For computations in nats write $\HH_\alpha=(\ln2)H_\alpha$,
$\HH=\HH_1$ and $\bar h_t=(\ln2)h_t$. For laws $R,P$ put
\[
 \KL RP=\sum_y R(y)\ln\frac{R(y)}{P(y)}.
\]
We omit zero terms and take the value $+\infty$ if $R\not\ll P$.
Convexity of $x\ln x$ gives nonnegativity, with equality only for
$R=P$. After the same randomized map is applied to both laws, the
new likelihood ratio is the conditional mean of the old one under
$P$, so divergence decreases. These arguments apply to densities
as well. Expanding a log likelihood ratio gives the chain rule
\[
 \KL{R_{XY}}{P_{XY}}
 =\KL{R_X}{P_X}+\E_R \KL{R_{Y|X}}{P_{Y|X}} .
\]
We use the corresponding chain rule for entropy and its subadditivity,
the latter by comparison with the product of the marginals.

\begin{lemma}[Changing the law]\label{change}
For finite laws and $R\ll P$,
\begin{align}
 \HH_\alpha(P)&=\max_{R\ll P}\bigl\{\HH(R)-\tfrac{\alpha}{1-\alpha}
                 \KL RP\bigr\} &&(0<\alpha<1), \label{varlow}\\
 \HH_\alpha(P)&\le\HH(R)+K\KL RP
 &&(1<\alpha\le\infty), \qquad K=(1-1/\alpha)^{-1}. \label{varhigh}
\end{align}
\end{lemma}
\begin{proof}
For finite positive $\alpha\ne1$, the divergence from $R$ to the
law proportional to $P^\alpha$ is
$(1-\alpha)(\HH_\alpha(P)-\HH(R))+\alpha\KL RP$.
At infinity $\HH(R)+\KL RP=-\E_R\ln P\ge-\ln\max P$.
\end{proof}

\begin{lemma}[One column]\label{one}
The entropy of the sum of $t$ independent bits is at most $h_t$.
For $t\ge2$ equality requires every bit to be fair.
\end{lemma}
\begin{proof}
Let $Y$ be the sum, let $p_i$ be the individual means and let $p$ be
their average. Exclude $p=0,1$, when the entropy vanishes. If $q$ is
the $\Bin(t,p)$ mass function, then $\HH(Y)\le\E f(Y)$ for $f=-\ln q$.
The ratios $q(k+1)/q(k)$ decrease strictly, so $\Delta^2 f>0$,
where $\Delta f(k)=f(k+1)-f(k)$. Given that the other bits sum to
$r$, replacing $p_i,p_l$ by their average raises the expectation by
$(p_i-p_l)^2\Delta^2 f(r)/4$. Repeatedly average the two extremes.
The sum of squared deviations from $p$ falls by half the squared
range at every step, so all means converge to $p$. This proves
$\HH(Y)\le\HH(\Bin(t,p))$, strictly unless the means coincide.

The latter entropy equals $t\HH(\Ber(p))-\E\ln\binom tJ$ for
$J\sim\Bin(t,p)$. Differentiating a binomial expectation of a fixed
function replaces the function by its forward difference, lowers
the trial count by one and multiplies by the original count, by
differentiation of each mass. Thus for $V\sim\Bin(t-2,p)$ the second
derivative is
\[
 -\frac{t}{p(1-p)}+
 t(t-1)\E\!\left[\ln\!\left(1+\frac1{V+1}\right)
          +\ln\!\left(1+\frac1{t-1-V}\right)\right].
\]
It is negative: use $\ln(1+x)\le x$ and
$\E[1/(V+1)]=(1-(1-p)^{t-1})/((t-1)p)$, by absorbing the denominator
into the binomial coefficient, and its reflection. Symmetry gives
the unique maximum at $p=1/2$.
\end{proof}

\paragraph{Vanishing average error.}
For $M$ equiprobable message tuples, revealing the error indicator and,
on failure, the tuple itself costs at most $1+P_e\log M$ bits, where
$P_e$ is the error probability. Thus $(1-P_e)\log M\le nh_t+1$ by
Lemma~\ref{one} and subadditivity.

For achievability, $h_s/s\ge h_t/t$ for $1\le s\le t$. Indeed, with
$h_0=0$, conditioning the last fair bit on the sum gives
$h_m-h_{m-1}=1-\E H(\Ber(B_m/m))$. Deleting one uniformly chosen
bit preserves the expected proportion of ones conditional on the
bits, so concavity of binary entropy makes the increments
nonincreasing. Give each sender $\lfloor 2^{n(h_t/t-\epsilon)}\rfloor$
messages with independent fair random codewords, $0<\epsilon<h_t/t$.
For each nonempty subset of $s$ senders the true partial sum has law
$p_s^{\otimes n}$. With probability tending to one its mass is at most
$2^{-n(h_s-\epsilon/2)}$ simultaneously for all these subsets, by the
law of large numbers applied to the negative log masses. Given the
transmitted words, each rival differing on exactly that subset matches
with probability equal to this mass. There are at most
$2^{ns(h_t/t-\epsilon)}$ such rivals. The total conditional error on
the good event is at most $2^t2^{-n\epsilon/2}$. Averaging supplies
deterministic encoders with vanishing average error $P_e$. If distinct
words are required, even revealing all other messages bounds each
sender's success probability by its fraction of distinct words.
Keeping one message per distinct word therefore retains at least
$(1-P_e)^t$ of all tuples, with average error at most
$P_e/(1-P_e)^t$ and unchanged limiting rate. Let $\epsilon\downarrow0$.

\section{Orders up to one}\label{low}

Throughout this section $\HH$ and $D$ use nats. Fix $0<\alpha<1$,
$\beta=1-\alpha$, $\lambda=\beta/\alpha$ and
$Z_*=\sum_{k=0}^t\binom tk^\alpha$. On a single column put
\[
 Q_X(x)=Z_*^{-1}\binom tk^{-\beta},\qquad
 Q_S(k)=Z_*^{-1}\binom tk^\alpha,\qquad k=\sum_i x_i .
\]
The two powers differ by one because exactly $\binom tk$ vectors have
sum $k$. Reflection gives fair one-bit marginals. We first establish
two properties of this same reference law.

\subsection{The hidden bias}

\begin{lemma}\label{mixture}
There is a finitely supported random variable $Z\in[0,1]$ such that
under $Q$, given $Z$, the bits are independent with law $\Ber(Z)$.
The conditional law of $Z$ given the bits depends only on their sum.
\end{lemma}

\begin{proof}
A mixture with odds $v$ contributes a factor $v^k/(1+v)^t$ to the
mass of each vector of weight $k$. To obtain the required moments,
take independent $G_l,G'_l$, $1\le l\le N$, of density proportional to
$x^{\beta-1}e^{-x}$ on $x>0$. A change of scale gives
$\E e^{wG_l}=(1-w)^{-\beta}$ for $w<1$. Define
\[
 V_N=\exp\sum_{l=1}^N\left(\frac{G_l}{t+l}-\frac{G'_l}{l}\right).
\]
For $0\le k\le t$ independence gives
\begin{align*}
 \E V_N^k
 &=\left[\prod_{l=1}^N\frac{t+l}{t+l-k}\frac{l}{l+k}\right]^\beta\\
 &=\left[\frac{k!(t-k)!}{t!}
          \frac{N!(N+t)!}{(N+k)!(N+t-k)!}\right]^\beta
   \longrightarrow \binom tk^{-\beta}.
\end{align*}
Reweight by $(1+V_N)^t/\E(1+V_N)^t$ and use the bias
$V_N/(1+V_N)$. The resulting vector masses $\E V_N^k/\E(1+V_N)^t$
converge to those of $Q_X$.

The convex hull of the curve $(z^k(1-z)^{t-k})_{k=0}^t$ on $[0,1]$
is compact: an affine dependence among more than $t+2$ points lets us
vary the weights until one vanishes, and combinations of at most $t+2$
points form a compact set. Continuous mixtures are limits of finite
ones. Hence the limiting mass vector itself has a finite mixture.
Bayes' formula gives the last assertion.
\end{proof}

\subsection{A scalar estimate}

A common tilt of all the bits changes only the count distribution.
The next inequality compares its log moment generating function with
that of a fair coin at a rescaled argument.

\begin{lemma}\label{mgf}
For all real $u$,
\begin{equation}\label{eqmgf}
 \ln\E_{Q_S} e^{uS}\le \alpha t\ln\frac{1+e^{u/\alpha}}{2}.
\end{equation}
\end{lemma}

\begin{proof}
Write $m=t$, $a=\alpha$ and take independent $J,J'$ of law
proportional to $\binom mk^a e^{uk}$ on $0\le k\le m$. Given
$s=J+J'$, the tilt disappears. Put $D_s=J-J'$ and $C=s(2m-s)$.
We prove
\begin{equation}\label{edgegoal}
 (2am-1)\E[D_s^2\mid s]\le C.
\end{equation}
By reflection take $s\le m$. The cases $s=0,1$ follow directly.
For $2\le s\le m$, the conditional probabilities
\[
 P(d)\ \propto\
 \left[\binom m{(s+d)/2}\binom m{(s-d)/2}\right]^a
 \quad (d=-s,-s+2,\ldots,s)
\]
are symmetric. Put $P(d)=0$ outside this support.

\smallskip
\noindent\emph{Summation by parts.}
For a real parameter $g$ the quadratic
$V(d)=C+(2am-1+g)d+gd^2$ satisfies
\[
 (d-1)V(d)-(d+1)V(-d)=2\bigl((2am-1)d^2-C\bigr).
\]
Multiply by $P(d)$ and sum. Reindexing by the midpoint $x$ of
adjacent sites gives
\[
 \sum_{x=-s-1,-s+1,\ldots,s+1}
 x\bigl[P(x+1)V(1+x)-P(x-1)V(1-x)\bigr].
\]
The exterior midpoints account for the boundary terms. By symmetry
it suffices to make each summand nonpositive for $x>0$. Define
\[
 M=m+1,\qquad A=s+1,\qquad B=2m-s+1,\qquad
 v=\artanh(x/A)+\artanh(x/B).
\]
For $x<A$ the ratio of the masses is
$P(x+1)/P(x-1)=[(A-x)(B-x)/((A+x)(B+x))]^a=e^{-2av}$.
At $x=A$ take $v=\infty$. Write $V(1\pm x)=W\pm J_0x$, where
\[
 W=C+2am-1+2g+gx^2,\qquad J_0=2am-1+3g .
\]
The required sign is equivalent to
\begin{equation}\label{cothgoal}
 W\ge J_0x\coth(av).
\end{equation}

\smallskip
\noindent\emph{Matching the constant term.}
Since $x\coth v=(AB+x^2)/(2M)$, choose $g$ so that
$2aM(C+2am-1+2g)=J_0AB$. With $AB=C+2m+1$ this gives
\[
 g=1-\frac{2(1-a)(2amM+C+2m+1)}{3C+6m+3-4aM},\qquad
 J_0=\frac{2aM(2am+3C-1)}{3C+6m+3-4aM}>0 ,
\]
since $4m-4\le C\le m^2$. The unmatched quadratic coefficient gives
\begin{equation}\label{match}
 \frac{aW}{J_0x}=\coth v-(1-a)\frac{x}{M}
                 \frac{2amM+C-M}{2am+3C-1}.
\end{equation}

For $y>0$ put $b(y)=\coth y-y/\sinh^2 y$ and $b(0)=0$. Then
$b(y)-\tanh(y/2)=(\sinh y-y)/\sinh^2 y\ge0$. Also $b$ is concave:
\[
 \tfrac12 b''(y)\sinh^4 y
   =\tfrac32\sinh(2y)-y(2+\cosh(2y))\le0 .
\]
The linear terms cancel, and the ratio of the first to the second
coefficient in degree $2k+1$, $k\ge1$, is $3/(2k+1)$. Integrate
the derivative of $r\coth(rv)$ and use $b(rv)\ge r b(v)$:
\begin{align*}
 \frac{\coth v-a\coth(av)}{1-a}
 &=\frac1{1-a}\int_a^1 b(rv)\,dr
 \ge\frac{1+a}{2}\tanh(v/2)
 \ge\frac{1+2a}{3}\frac{Mx}{AB}.
\end{align*}
Indeed, concavity of $\tanh$ gives
$\tanh(v/2)\ge(x/A+x/B)/2$, and the endpoint follows by a limit.

To dominate the last term in \eqref{match}, we need only
\[
 (1+2a)M^2(2am+3C-1)-3(C+2m+1)(2amM+C-M)\ge0 .
\]
This polynomial is concave in $C$. At $C=4m-4,m^2$ respectively it
is quadratic in $a$ with leading coefficient $4mM^2$ and negative
discriminants whose absolute values are
\[
 4M^2(23m^4-82m^3+201m^2+2m-169),\qquad
 4M^4(8m^2+4m-1).
\]
Both are positive since $m\ge2$ (expand the quartic in $m-2$).
This proves \eqref{cothgoal} and hence \eqref{edgegoal}.

\smallskip
\noindent\emph{Removing the conditioning.}
On averaging, $\E D_s^2=2\Var J$ and
$\E(C+D_s^2)=4\E J\,\E(m-J)$, by independence and symmetry.
Thus $am\Var J\le\E J\,\E(m-J)$. For $p(u)=\E J/m$,
\[
 \frac{d}{du}\ln\frac{p(u)}{1-p(u)}
 =\frac{\Var J}{mp(u)(1-p(u))}\le\frac1a.
\]
Since $p(0)=1/2$, integration gives $p(u)\le e^{u/a}/(1+e^{u/a})$
for $u\ge0$. Integrate once more, using
$(\ln\E_{Q_S}e^{uS})'=mp(u)$, and reflect $S$ about $m/2$ to cover
$u<0$.
\end{proof}

\subsection{Revealing the biases in order}

Let $U_n$ denote the uniform binary word. In the next two lemmas the
test law $R$ on a column or on an array need not have independent
senders. The dependence penalty will enter only when we return to the
original law.

\begin{lemma}[One bias]\label{onebias}
Extend any column law $R_X$ using $Q_{Z|S}$ from Lemma~\ref{mixture}.
For each $i$ put
\[
 A_i=\KL{R_{X_i}}{U_1}
       -\E_R\KL{R_{X_i|Z}}{\Ber(Z)}.
\]
Then $\sum_i A_i\le\KL{R_Z}{Q_Z}+\lambda\KL{R_S}{Q_S}$.
\end{lemma}

\begin{proof}
By the chain rule in two orders,
$A_i=\KL{R_Z}{Q_Z}-\E_R\KL{R_{Z|X_i}}{Q_{Z|X_i}}$.
Symmetrizing $R_X$ over the senders preserves $(S,Z)$ in law and
cannot decrease $\sum_i A_i$: the averaged conditional divergence
is convex in the joint law, by convexity at each conditioning value,
and the reference kernels are identical. With $p=\E_R S/t$ and
$p_Z=\E_R[S\mid Z]/t$ the symmetrized inequality reads
\[
 t\,d(p\Vert1/2)\le\KL{R_Z}{Q_Z}
     +t\E_R d(p_Z\Vert Z)+\lambda\KL{R_S}{Q_S},
\]
where $d$ is the divergence of Bernoulli laws. For a real function
$f$ the inequality $\KL RP\ge \E_R f-\ln\E_P e^f$ follows by
comparison with the tilted law. Apply it to the conditional bit
with $f(x)=ux$ and then to the bias with
$f(z)=t\ln(1-z+ze^u)$. The first two terms together are at least
\[
 tup-\ln\E_{Q_Z}(1-Z+Ze^u)^t=tup-\ln\E_{Q_S}e^{uS}.
\]
The last divergence before multiplication by $\lambda$ has the same
lower bound. Since $1+\lambda=1/\alpha$, Lemma~\ref{mgf} bounds the
right-hand side below by
$t[(u/\alpha)p-\ln((1+e^{u/\alpha})/2)]$.
Optimize at $u/\alpha=\ln(p/(1-p))$, with limiting choices at $0,1$.
\end{proof}

\begin{lemma}[Tensorization]\label{tensor}
For any joint law $R$ of $t$ words, with $Q^n$ the product of the
column references,
\begin{equation}\label{tensorbound}
 \sum_i\KL{R_{X_i}}{U_n}
 \le \KL{R_X}{Q_X^n}+\lambda\KL{R_S}{Q_S^n}.
\end{equation}
\end{lemma}

\begin{proof}
Draw $Z^n$ from $\prod_j Q_{Z_j|S_j}$ under $R$. This is also the
reference posterior given the entire array. Put
$D_Z=\KL{R_{Z^n}}{Q_Z^n}$. Conditional on the biases, the reference
law factors across senders, so
\begin{equation}\label{dropTC}
 \KL{R_X}{Q_X^n}
 \ge D_Z+\sum_i\E_R\KL{R_{X_i|Z^n}}{Q_{X_i|Z^n}} .
\end{equation}
The discarded term is the conditional divergence from the product
of the sender marginals under $R$. Subtract the $i$th summand here
from $\KL{R_{X_i}}{U_n}$. By the chain rule the difference equals
\[
 D_Z-\E_R\KL{R_{Z^n|X_i}}{Q_{Z^n|X_i}}
 \le\sum_{j=1}^n\E_R\left[
 \KL{R_{Z_j|Z_{<j}}}{Q_Z}
 -\KL{R_{Z_j|X_{ij},Z_{<j}}}{Q_{Z_j|X_{ij}}}\right].
\]
Indeed the reference kernel in the subtracted term at step $j$
uses only $X_{ij}$. Dropping the other input coordinates from the
conditioning decreases that divergence by convexity, explaining the
direction of the inequality.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
 cell/.style={draw,minimum height=6.5mm,minimum width=12mm,inner sep=2pt}]
 \node[cell] (p) at (0,0) {$S_{<j}$};
 \node[cell] (x) at (4,0) {$X_{\cdot j}$};
 \node[cell] (s) at (7,0) {$S_j$};
 \node[cell] (q) at (0,-1.45) {$Z_{<j}$};
 \node[cell] (z) at (7,-1.45) {$Z_j$};
 \draw[->] (p)--node[above] {$R_{X_{\cdot j}\mid S_{<j}}$} (x);
 \draw[->] (x)--node[above] {count} (s);
 \draw[->] (p)--node[left] {$Q^{j-1}_{Z\mid S}$} (q);
 \draw[->] (s)--node[right] {$Q_{Z\mid S}$} (z);
 \draw[->,dashed] (q)--node[below] {prediction from less information} (z);
\end{tikzpicture}
\caption{The solid arrows describe the count process and posterior
draws. The dashed arrow denotes prediction, not an additional sampling
step. The old biases predict the new one only through information
retained about the old counts.}\label{biasfig}
\end{figure}

Given $Z_{<j}$ the posterior for the current bias is still $Q_{Z_j|S_j}$.
Summing the brackets over $i$ and applying Lemma~\ref{onebias}
conditionally bounds the total difference by
\[
 D_Z+\lambda\sum_j\E_R\KL{R_{S_j|Z_{<j}}}{Q_S}
 \le D_Z+\lambda\KL{R_S}{Q_S^n}.
\]
For the last step, $Z_{<j}$ is drawn using only $S_{<j}$, independently
of $S_j$ conditional on this past (Figure~\ref{biasfig}). Replacing
the biases by the counts therefore increases the averaged divergence.
Combine with \eqref{dropTC}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for $\alpha\le1$ and Corollary~\ref{shared}]
Write $\TC_R=\sum_i\HH_R(X_i)-\HH_R(X)$. Expanding
\eqref{tensorbound} cancels the coefficients of
$\sum_j\E_R\ln\binom t{S_j}$ because $\lambda\alpha=\beta$. This gives
\[
 \HH_R(S)-\lambda^{-1}\TC_R
 \le n\frac{\ln Z_*-\alpha t\ln2}{\beta}=n\HH_\alpha(B_t).
\]
For the original independent law $P_X=\prod_i P_i$,
$\KL{R_X}{P_X}=\TC_R+\sum_i\KL{R_{X_i}}{P_i}\ge\TC_R$.
At fixed $R_S\ll P_S$ equality in data processing from $X$ to $S$
is obtained by lifting $R_S$ with $P_{X|S}$. Consequently
\eqref{varlow} gives
\[
 \HH_\alpha(P_S)=\max_{R_X\ll P_X}
   \{\HH_R(S)-\lambda^{-1}\KL{R_X}{P_X}\}\le n\HH_\alpha(B_t).
\]
Fair bits give equality. Order zero follows by counting the $(t+1)^n$
possible sums and order one by continuity. The attaining inputs have
identical laws.
\end{proof}

\section{Above one: many senders}\label{many}

Fix $1<\alpha\le\infty$ and $K=(1-1/\alpha)^{-1}$.
We compute in nats. In \eqref{varhigh} the law $R$ may introduce
dependence between senders. We shall preserve the original law of each
of two groups but change the dependence between them. The entropic
cost of correlating two Gaussian vectors is quadratic in the
correlation; the change in the second moment of the sum will have a
linear term.

\subsection{A Gaussian reference}

Set
\[
 \sigma^2=t/4,\quad v=1/(12\sigma^2),\quad
 \eta=\tfrac12\ln(2\pi e\sigma^2),\quad d=\eta-\HH_\alpha(S)/n.
\]
For $Z_i=(X_i-\E X_i)/\sigma$ and $Z=\sum_i Z_i$ we have
$\sum_i\E\norm{Z_i}^2=\E\norm Z^2\le n$, by independence of the
senders. Add an independent random vector $J$ uniform on
$[-1/(2\sigma),1/(2\sigma)]^n$. The density of $W=Z+J$ is constant
on cells with disjoint interiors. Its differential entropy is
$h_{\rm d}(W)=\HH(S)-n\ln\sigma$. More generally, for a changed
law with $\E\norm Z^2\le n\tau$, comparison of the jittered density
with the centered normal of covariance $(\tau+v)I$ gives
\begin{equation}\label{jitter}
 \HH(S)/n\le\eta+\tfrac12\ln(\tau+v).
\end{equation}
Indeed $\E\norm W^2\le n(\tau+v)$ and the negative log normal
density is affine in $\norm W^2$. In particular $d\ge-\half\ln(1+v)$
by \eqref{varhigh} with unchanged law.

\begin{lemma}[A coupling]\label{gausscouple}
One can couple the original tuple to $G\sim N(0,I_n)$ so that
$n^{-1}\E\ip GZ\ge e^{-d}-\sqrt v$.
\end{lemma}

\begin{proof}
Generate $W_j$ conditionally on $W_{<j}$ by the increasing quantile
map $T_j$ of the fresh normal $G_j$. Each conditional density is a
finite mixture of uniforms on disjoint intervals. Off the finitely
many break points the derivative is the normal density at $G_j$
divided by the conditional density at $W_j$. Taking logarithms and
averaging gives
\[
 \sum_j\E\ln T'_j(G_j)=h_{\rm d}(W)-\tfrac n2\ln(2\pi e)
 =\HH(S)-n\eta\ge-nd .
\]
The conditional masses come from finitely many past cells, so these
expectations are finite. Gaussian integration by parts on each
piece gives $\E[G_j W_j]\ge\E T'_j(G_j)$: each upward jump adds
its size times the normal density, and endpoint terms at infinity
vanish since $T_j$ is bounded. Jensen's inequality yields
$\E\ip GW\ge ne^{-d}$. Recover $Z$ from its cell and sample the tuple
from its original conditional law given $Z$. The estimate follows
from $|\E\ip GJ|\le n\sqrt v$, by Cauchy--Schwarz.
\end{proof}

Put $M_i=\E[Z_iG^{\mathsf T}]$, $M=\sum_i M_i$ and use the Frobenius
norm $\norm{\cdot}_F$. We have
\begin{equation}\label{linear}
 A=\norm M_F^2/n\ge \ell=(e^{-d}-\sqrt v)_+^2,\qquad
 B=\sum_i\norm{M_i}_F^2/n\le2/\pi.
\end{equation}
The first bound uses $(\operatorname{tr}M)^2\le n\norm M_F^2$ when the
trace is positive. For the second, test a row of $M_i$ against a
unit vector. As the Gaussian projection has mean zero, the bit can
be centered at $1/2$ instead of its mean. Thus the row norm is at
most $(2\sigma)^{-1}\sqrt{2/\pi}$, using the mean absolute value of
a standard normal. If $d$ and $v$ are small, the full squared norm
exceeds the sum of the individual squared norms.

\subsection{Correlated sampling}

\begin{lemma}[Expansion of the conditional means]\label{hermite}
Let $(G,G')$ be jointly Gaussian with standard $n$-dimensional
marginals and cross-covariance $rI$, $|r|<1$. Draw $Y,Y'$ from
the same conditional law at $G,G'$, independently given both. For a
centered square-integrable vector $Y$,
\[
 \E\ip Y{Y'}=\sum_{k\ge1}r^k b_k,\qquad b_k\ge0,\quad
 b_1=\norm{\E[YG^{\mathsf T}]}_F^2,\quad \sum_k b_k\le\E\norm Y^2 .
\]
\end{lemma}

\begin{proof}
Write $e^{sx-s^2/2}=\sum_{k\ge0}H_k^*(x)s^k/\sqrt{k!}$.
For two scalar standard normals of correlation $r$, the expectation of
the product of the generating functions at $s,w$ is $e^{rsw}$.
Differentiation at zero is justified by Gaussian decay and gives
$\E H_k^*(G_j)H_l^*(G'_j)=\mathbf1_{k=l}r^k$, also for $r=1$.
Thus the coordinate products $H_\nu^*$ indexed by multi-indices
$\nu$ are orthonormal for the standard normal law.

Under independent Gaussian measure, the density ratio of the
correlated pair has squared integral $(1-r^2)^{-n}$. For one coordinate
pair the squared ratio times the independent density has prefactor
$1/(2\pi(1-r^2))$ and a Gaussian quadratic form with eigenvalues
$(1-r)/(1+r)$ and its reciprocal, giving the stated integral by
multiplication. The Fourier coefficients against
$H_\nu^*(G)H_\mu^*(G')$ are $\mathbf1_{\nu=\mu}r^{|\nu|}$.
Their squared sum is exactly $(1-r^2)^{-n}$ by geometric series,
so the expansion converges in mean square.

Writing $m(g)=\E[Y\mid G=g]$, integrate that expansion against
$\ip{m(G)}{m(G')}$, square-integrable under independent measure.
Conditional independence gives the desired expectation with
$b_k=\sum_{|\nu|=k}\norm{\E[YH_\nu^*(G)]}^2$. The constant term
vanishes by centering, the first-degree functions are the coordinates,
and Bessel's inequality gives the sum bound.
\end{proof}

Choose $r=-u$ with $0<u<1$. Use the coupling of
Lemma~\ref{gausscouple} as a kernel from $G$ to the original tuple.
Draw two conditionally independent tuples as in Lemma~\ref{hermite}
and form a new tuple using the first on a fixed set $D$ of senders
and the second on its complement (Figure~\ref{splitfig}). Each group
retains its law. Starting instead from independent Gaussians produces
the original product law, so the divergence of the new output from
the old one is at most
\begin{equation}\label{gaussprice}
 -\tfrac n2\ln(1-u^2).
\end{equation}
This is the divergence of the two Gaussian laws: the determinant of
the correlated covariance is $(1-u^2)^n$, and the expected quadratic
terms in the log density ratio cancel.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
 book/.style={draw,minimum height=.56cm,minimum width=1.18cm,inner sep=2pt}]
 \node (g) at (-3.0,0) {$G$};
 \node (h) at (3.0,0) {$G'$};
 \draw[<->] (g)--node[above] {cross-covariance $-uI$} (h);
 \foreach \i/\x/\a/\b in {1/-4.77/12/0,2/-3.59/0/12,3/-2.41/12/0,4/-1.23/0/12}{
   \node[book,fill=black!\a] (a\i) at (\x,-1.13) {$Z_{\i}$};
   \node[book,fill=black!\b] (b\i) at (\x+6,-1.13) {$Z'_{\i}$};}
 \draw[->] (g)--(-3.0,-.84); \draw[->] (h)--(3.0,-.84);
 \node (d) at (-3,-2.2) {$Z_1+Z_3$};
 \node (e) at (3,-2.2) {$Z'_2+Z'_4$};
 \draw[->] (a1.south)--(d); \draw[->] (a3.south)--(d);
 \draw[->] (b2.south)--(e); \draw[->] (b4.south)--(e);
 \node (s) at (0,-2.95) {new sum};
 \draw[->] (d)--(s); \draw[->] (e)--(s);
\end{tikzpicture}
\caption{Two draws from the same conditional law for $t=4$,
$D=\{1,3\}$. Each draw contains all senders. Only the shaded entries
are used. The relative entropy is charged once for the pair of
references, irrespective of the size of either group.}\label{splitfig}
\end{figure}

Lemma~\ref{hermite} and the total second moment bound give
\begin{align*}
 n^{-1}\E\ip Z{Z'}&\le -uA+u^2(1-A),\\
 n^{-1}\sum_i\E\ip{Z_i}{Z'_i}&\ge -uB-u^3(1-B).
\end{align*}
In the second line only odd degrees at least three can lower the
first-order term. Choose membership in $D$ by independent fair bits.
The expected cross inner product, averaged also over $D$, is
\[
 \tfrac14\left(\E\ip Z{Z'}-\sum_i\E\ip{Z_i}{Z'_i}\right),
\]
since each ordered pair of distinct senders crosses in the prescribed
direction with probability $1/4$. By \eqref{linear} some fixed
partition therefore has expected cross inner product at most $-nR$,
where
\[
 R=\frac u4\left[(1-2/\pi)(1-u^2)-(1+u)(1-\ell)\right].
\]
Within each group the second moments are unchanged. Thus the new
normalized sum has second moment at most $n(1-2R)$. Applying
\eqref{jitter}, \eqref{gaussprice} and \eqref{varhigh} gives
\begin{equation}\label{master}
 d\ge-\tfrac12\ln(1-2R+v)+\tfrac K2\ln(1-u^2).
\end{equation}

\subsection{A uniform asymptotic constant}

For fixed $K$, suppose there are arbitrarily large $t$ with inputs
of some length satisfying $d\le0.0038/K$. Then
$1-\ell\le0.0076/K+o(1)$ as $t\to\infty$, from $e^{-x}\ge1-x$
and $v\to0$. Take $u=0.08/K$. Using $1-2/\pi>0.363$,
$-\ln(1-x)\ge x$ and $\ln(1-u^2)\ge-u^2/(1-u^2)$, \eqref{master}
gives
\[
 Kd\ge 0.02(0.363\cdot0.9936-1.08\cdot0.0076)
       -0.0032/0.9936-o(1)>0.0038
\]
eventually, a contradiction. All errors here are independent of $n$.

To compare with the binomial benchmark, put $f(k)=-\ln p_t(k)$.
Fourier coefficient extraction gives
\[
 \max_k p_t(k)\le\frac1{2\pi}\int_{-\pi}^{\pi}\cos^t(x/2)\,dx
 \le\sqrt{\frac{2}{\pi t}},
\]
since $\ln\cos y\le-y^2/2$ on $|y|<\pi/2$ by $\tan y\ge y$ for
$y\ge0$ there. For $t/2\le k<t$,
\[
 f(k+1)-f(k)=2\artanh\frac{2k+1-t}{t+1}
 \ge \frac{2(2k+1-t)}{t+1}.
\]
Summing from the upper mode and reflecting gives
$f(k)\ge\min f+((2k-t)^2-1)/(2(t+1))$.
Since $\E(2B_t-t)^2=t$, averaging and using \eqref{jitter} yields
\begin{equation}\label{sandwich}
 \eta-\frac1{t+1}\le\bar h_t\le\eta+\tfrac12\ln(1+v).
\end{equation}
Thus the lower limit of $h_t-\Lambda_t(\alpha)$ is at least
$0.0038/(K\ln2)>0.0054/K$. This comparison alone does not handle
fixed $t$: the jitter variance then stays positive.

\section{Above one: a fixed number of senders}\label{fixed}

Keep $K$ fixed and compute in nats. At fixed $t$ the exact reference
is $p_t$, and its negative log mass $f$ is not quadratic. Changing a
single sender makes the change of $f$ exactly linear in that sender's
sign. We estimate the resulting coefficient function rather than
approximating the whole distribution by a normal law.

Suppose $\HH_\alpha(S)/n\to\bar h_t$ along a sequence of independent
inputs. By independent repetition we can take $n\to\infty$. Since
$\HH_\alpha(S)\le\HH(S)\le\sum_j\HH(S_j)\le n\bar h_t$, the average
column entropy deficit tends to zero. The possible $t$-tuples of bit
means form a compact cube. By Lemma~\ref{one}, outside any neighborhood
of the all-fair point the deficit has a positive minimum. Thus the
column average of every continuous function of the means converges
to its all-fair value. In particular
\begin{equation}\label{close}
 \E\sum_j f(S_j)=n\bar h_t+o(n),\qquad
 \KL{P_S}{p_t^{\otimes n}}=\E\sum_j f(S_j)-\HH(S)=o(n).
\end{equation}

\subsection{Reference signs and their linear span}

Couple $S$ sequentially to a vector $\widetilde S$ with law
$p_t^{\otimes n}$. Given both pasts, couple $P_{S_j|S_{<j}}$ to
$p_t$ by matching their common mass first. The expected sum of the
conditional divergences is $o(n)$ by the chain rule. On the finite
probability simplex, divergence to $p_t$ has a positive minimum at
any fixed positive distance in total variation. Hence the expected
number of mismatches is $o(n)$.

Given $\widetilde S$, independently and uniformly arrange its ones
within each column of a $t$-by-$n$ array, and replace each bit $x$ by
$2x-1$. The resulting array $G$ consists of independent fair signs.
Given $S$, sample the input tuple from its original posterior,
independently of the reference conditional on $S$. The law of the
tuple given $G$ depends only on the column sums of $G$.

Use the real $L^2$ inner product $\ip AB=\E[AB]$ and let $\Pi$ be
orthogonal projection onto the span of the $nt$ signs. Put
\[
 U_{ij}=2X_{ij}-1,\qquad Y_{ij}=U_{ij}-\E U_{ij},
 \qquad T_j=\sum_i Y_{ij}.
\]
The uncentered column sum differs from $\sum_i G_{ij}$ by at most
$2t$ on a mismatch and is identical otherwise. Centering does not
increase squared distance to the centered reference. Contractivity
of $\Pi$ and the triangle inequality on the direct sum of the column
spaces therefore give
\begin{equation}\label{totproj}
 \left(\sum_j\norm{\Pi T_j}_2^2\right)^{1/2}
 \ge\sqrt{nt}-o(\sqrt n).
\end{equation}

\begin{lemma}[Projection of a bit]\label{bit}
For every $i,j$,
\[
 \norm{\Pi Y_{ij}}_2^2\le1-\delta_t,\qquad
 \delta_t=\frac{2-2/t}{(1+\sqrt5)^2}.
\]
\end{lemma}

\begin{proof}
If the projection is nonzero, normalize it to
$L=\Pi Y_{ij}/\norm{\Pi Y_{ij}}_2=\sum_k a_kG_k$ using a single
index for the array. The coefficients are constant within each
reference column by the symmetry of the posterior. Thus
$\sum_k a_k^2=1$ and $a_k^2\le1/t$. The projection norm equals
$\E[U_{ij}L]\le z=\E|L|$. Writing $m_l=\E L^l$, expansion over
even multiplicities gives
\[
 m_4=3-2\sum_k a_k^4\ge3-2/t,\qquad
 m_6=15-30\sum_k a_k^4+16\sum_k a_k^6\le7m_4-6 .
\]
The last step uses $\sum a_k^6\le\sum a_k^4$. Since $m_2=1$,
\begin{align*}
 m_4-1
 &=\E[(|L|-z)(|L|+z)(L^2-1)]\\
 &\le\sqrt{1-z^2}\left(\sqrt{m_6-2m_4+1}+z\sqrt{m_4-1}\right)\\
 &\le\sqrt{1-z^2}(1+\sqrt5)\sqrt{m_4-1}
\end{align*}
by Cauchy--Schwarz and the triangle inequality. Divide by
$\sqrt{m_4-1}>0$ and square. The zero projection satisfies the same
bound.
\end{proof}

\subsection{The cost of changing one bit}

Fix a sender $i$ and write $W_{ij}=\sum_{l\ne i}U_{lj}$. Holding the
other signs fixed, the two possible counts are consecutive. Taking
half the difference of their $f$-values shows that
\[
 f(S_j)=a_t(W_{ij})+U_{ij}b_t(W_{ij}),\qquad
 b_t(w)=\artanh\frac{w}{t+1},
\]
where $a_t$ is the average of the two values. Write
$b_t(w)=c_t(w+r_t(w))$ with $c_2=\artanh(1/3)$ and $c_t=1/t$
for $t\ge3$. The residual $r_2$ vanishes on $\{-1,1\}$.

\begin{lemma}[Residual]\label{res}
If $W$ is a sum of $t-1$ independent fair signs and $t\ge3$, then
$\E r_t(W)^2<1/16$.
\end{lemma}
\begin{proof}
Put $q=t+1$ and $x=W/q$. Since $1-x^2\ge4t/q^2$, the series for
$\artanh$ gives
\[
 0\le\artanh|x|-|x|\le |x|^3/3+|x|^5q^2/(20t).
\]
The terms $t(\artanh x-x)$ and $x$ in their difference $r_t(W)$
have the same sign. Hence the square of the difference is at most
the sum of their squares. Every term contributing to $\E W^{2l}$
admits a pairing of equal indices; counting all pairings gives
$\E W^{2l}\le(2l-1)!!\,t^l$. By the $L^2$ triangle inequality,
\[
 \E r_t(W)^2\le \frac{1+(\sqrt{15}/3+\sqrt{945}/20)^2}{t}
 <\frac1{16}\qquad(t\ge150).
\]
For $3\le t<150$ the finite rational certificate in
Appendix~\ref{resapp} bounds each binomial average strictly by
$1/16$.
\end{proof}

Independence across senders gives $\ip{Y_{ij}}{r_t(W_{ij})}=0$.
This removes half of the apparent error in projecting the residual:
since $2\Pi-I$ is an isometry,
\begin{equation}\label{reflection}
 |\ip{\Pi Y_{ij}}{\Pi r_t(W_{ij})}|
 =\tfrac12|\ip{(2\Pi-I)Y_{ij}}{r_t(W_{ij})}|
 \le\tfrac12\norm{r_t(W_{ij})}_2.
\end{equation}
For each $i$, the column average of $\E r_t(W_{ij})^2$ converges
to the fair value by the compactness argument above. Also
$\Pi W_{ij}=\Pi T_j-\Pi Y_{ij}$. Summing, using \eqref{totproj},
Lemma~\ref{bit}, \eqref{reflection} and Cauchy--Schwarz, yields
\begin{align}
 \sum_{i,j}\ip{\Pi Y_{ij}}{\Pi b_t(W_{ij})}
 &\ge c_t\left(\sum_j\norm{\Pi T_j}_2^2-
      \sum_{i,j}\norm{\Pi Y_{ij}}_2^2-
      \tfrac12\sum_{i,j}\norm{r_t(W_{ij})}_2\right)\notag\\
 &\ge c_tnt\left(\delta_t-\tfrac18\mathbf1_{t\ge3}-o(1)\right).
 \label{saving}
\end{align}
Here $\delta_t\ge\delta_3>1/8$ for $t\ge3$, while $t=2$ incurs no
residual cost. Thus for each sufficiently long block there is a sender
$i$ whose sum over $j$ is at least $\gamma_t n$ for a constant
$\gamma_t>0$ independent of the block.

\subsection{A perturbation of the tuple}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Let $(G,G')$ now have independent corresponding sign pairs of
correlation $-u$, $0<u<1$. Given both arrays, draw two input tuples
independently from the conditional laws at $G$ and $G'$. Keep sender
$i$ from the first, all other senders from the second.

For functions $A,B$ of the first and second tuples respectively,
view their projections in the same one-copy space. The new expectation
satisfies
\begin{equation}\label{walsh}
 \E_{\rm new} AB=\E A\,\E B-u\ip{\Pi A}{\Pi B}+\mathcal E,\qquad
 |\mathcal E|\le u^2\norm A_2\norm B_2.
\end{equation}
Indeed the products of signs indexed by all subsets form an
orthonormal basis, by independence and dimension. Expand the two
conditional means in this basis. Only matching subsets survive
in expectation, contributing $(-u)^k$ for size $k$. Cauchy--Schwarz
and contraction under conditional expectation bound the sum over
$k\ge2$ as stated.

Apply \eqref{walsh} with $A=U_{ij}$ and $B=b_t(W_{ij})$. Under the
original law these are independent. The remaining term $a_t(W_{ij})$
keeps its law. Thus \eqref{close} and \eqref{saving} bound the new
expected cost by
\[
 \E_{\rm new}\sum_j f(S_j)\le n\bar h_t+o(n)-u\gamma_t n+
             nu^2\max_{|w|\le t-1}|b_t(w)|.
\]
The new entropy is at most this cross-entropy with $p_t^{\otimes n}$.
Relative to independent signs one pair has density $1-ugg'$.
Using $\ln x\le x-1$ bounds its divergence by $u^2$. Data processing
therefore bounds the output divergence by $ntu^2$, since independent
arrays give the original product law after selecting the two groups.
By \eqref{varhigh},
\[
 \frac{\HH_\alpha(S)}n\le \bar h_t+o(1)-u\gamma_t+
 u^2\bigl(\max_{|w|\le t-1}|b_t(w)|+Kt\bigr).
\]
Choosing $u$ small and fixed contradicts the assumed convergence.
Thus every fixed $t$ has a strict gap. The positive lower limit
from \S\ref{many} bounds the tail uniformly, and the minimum over
the remaining finitely many $t$ is positive.
\end{proof}

\section{Zero error and a recursive construction}\label{codes}

We return to bits. Khachatrian and Martirossian \cite{KM} constructed
codes for general sender counts by combining users of a binary code;
see also Khachatrian \cite[Corollary~19 and Theorem~21]{Ksurvey}.
For the additive estimate below it suffices to combine two shorter
codes and decode one extra word by parity. The estimate is uniform
rather than optimized for small $t$: for example, at six senders the
table in \cite[p.~195]{Ksurvey} gives rate $2$, and Balogh et al.\
\cite[Table~1]{Balogh} give a rate above $2.0052$.

\begin{proof}[Proof of Corollary~\ref{zero}]
For independent uniform words from codebooks of total size
$M=\prod_i|A_i|$, if no output has more than $L$ representations,
then $\max_y\Pr(S=y)\le L/M$. Hence
\[
 \frac{\log M}n\le\Lambda_t(\infty)+\frac{\log L}n .
\]
With $\log L=o(n)$, Theorem~\ref{main} gives a strict upper bound
on the asymptotic rate. In particular the zero-error gap is uniformly
positive. At infinity the lower limit from \S\ref{many} is at least
$0.0038/\ln2>0.0054$. Section~\ref{pre} gave the ordinary capacity.

For the other inequality, let two zero-error codes with $a,b\ge1$
senders have the same length $m$, after repetition if necessary.
Replace each word $x$ of the first group by $(x,x)$ and each $y$ of
the second by $(y,\mathbf1-y)$. Add one sender using $(z,0)$ for
arbitrary $z\in\{0,1\}^m$. If the old sums are $X,Y$, the two received
halves are
\[
 U=X+Y+z,\qquad V=X+b\mathbf1-Y .
\]
The parity of $U+V-b\mathbf1$ recovers $z$, then both sums are
known. Taking the suprema over the two codes yields
\begin{equation}\label{rec}
 C_0(a+b+1)\ge(1+C_0(a)+C_0(b))/2.
\end{equation}

Write $t+1=2^k x$ with $1\le x<2$. Let $F$ interpolate linearly
between the values $1,\half\log6,3/2$ at $1,3/2,2$ respectively.
Then
\begin{equation}\label{interp}
 C_0(t)\ge(k-1)/2+F(x).
\end{equation}
For $t=1$ use all bits, and for $t=2$ use
$\{00,11\},\{00,01,10\}$. The bound for $t=3$ follows by
\eqref{rec}. For $k\ge2$ take $a+1,b+1$ to be the floor and ceiling
of $(t+1)/2$. On $[2^{k-1},2^k]$ the preceding interpolation has
integer break points and agrees at the endpoints with the adjoining
intervals. Thus the two consecutive or equal arguments lie on a
common affine piece. Averaging the two induction hypotheses in
\eqref{rec} gives \eqref{interp}.

By \eqref{sandwich} and $t+1/3<t+1$,
\[
 h_t-C_0(t)<\tfrac12\log(\pi e)+
      \max_{1\le x\le2}\{\tfrac12\log x-F(x)\}.
\]
For a segment through $(c,F(c))$ of slope $l/\ln2$, the maximum
over its extended line occurs at $x=1/(2l)$. In nats the expression
including the constant there is
$\half\ln(\pi/(2l))+cl-F(c)\ln2$.
For $(c,l)=(1,\ln(3/2)),(3/2,\ln(4/3))$ these numbers are below
$0.38950$ and $0.38442$ respectively, both less than $0.562\ln2$.
For example, use $\pi<3.14160$, $\ln2>0.69314$,
$\half\ln6>0.89587$, $0.40546<\ln(3/2)<0.40547$ and
$0.28768<\ln(4/3)<0.28769$.
The remaining logarithms are below $1.35432$ and $1.69750$:
use $\ln y=2\artanh((y-1)/(y+1))$ through degree $51$, bounding
the tail for argument $z$ by $2|z|^{53}/(53(1-z^2))$.
The bounds $3.14159<\pi<3.14160$ used here and in \S\ref{many}
also follow by the alternating series through degree $11$ in
$\pi/4=4\arctan(1/5)-\arctan(1/239)$.
\end{proof}

\section{Lists and min-entropy}\label{listsec}

For a fixed output, representations by two words form a matching:
each word on one side determines at most one word on the other.
Independent sampling of words therefore gives independent indicators
for all representations of that output.

\begin{proof}[Proof of Theorem~\ref{lists}]
Corollary~\ref{zero} gives the upper bound. For the converse fix
independent input laws $P,Q$ at length $n$, and let $u,v,w$ be the
min-entropies in bits of the first word, the second word and the
sum. A most likely pair shows $w\le u+v$. If one input is
deterministic, $w\le n$ and a singleton book paired with the whole
cube attains rate one. Otherwise $u,v,w>0$. Given $0<\epsilon<w$,
choose $0<r\le u$, $0<s\le v$ with $r+s=w-\epsilon$.

Select length-$kn$ words independently with probabilities
$2^{kr}P^{\otimes k}(x)$ in the first book and
$2^{ks}Q^{\otimes k}(y)$ in the second. These do not exceed one.
Each book size has variance at most its mean, so with probability
tending to one the sizes are at least $2^{kr}/2,2^{ks}/2$.
For any one output the selected representations have total expected
count at most $2^{-k\epsilon}$. The matching property and a union
bound over sets of $L+1$ representations give probability at most
$2^{-k\epsilon(L+1)}/(L+1)!$ of exceeding $L$. Take a fixed integer
$L$ with $\epsilon(L+1)>n\log3$. The union bound over $3^{kn}$
outputs then tends to zero. Along these lengths the limit superior
of the best rate is at least $(w-\epsilon)/n$.
Let $\epsilon$ decrease to zero and optimize over the initial laws
and length.
\end{proof}

\section{Limits of the collision entropy bound}\label{collsec}

Collision entropy in bits is $-\log\Pr(S=S')$, with $S'$ an
independent copy of $S$. When the sender laws may differ, their
internal correlations can reduce this probability. We give one
finite example and one construction for many senders.

\subsection{Two different laws at length fourteen}

Index the bits by $0,\ldots,12,\infty$, with $\infty$ in position
$13$. Use the same four permutations of the cube for both laws.
The first two permute positions by $i\mapsto i+1$ and $i\mapsto4i$
modulo $13$, fixing $\infty$. The third complements the source bits
at nonzero quadratic nonresidues modulo $13$, then exchanges $0$ and
$\infty$ and sends $i\mapsto i^{-1}$ on the remaining positions.
The fourth complements every bit. Each orbit is named by the minimum
of $\sum_{i=0}^{13}2^i x_i$. Give each word of an orbit the two
respective integer weights $p,q$ in Table~\ref{weights}, divided by
$T=1\,638\,768$.

\begin{table}[tb]
\centering
\caption{Weights per word, not per orbit, in the length-fourteen example.}
\label{weights}
\begin{tabular}{rrr@{\qquad\qquad}rrr}
\toprule
Minimum&$p$&$q$&Minimum&$p$&$q$\\
\midrule
0&319&0&85&0&15\\
1&282&0&133&0&0\\
3&295&0&149&0&94\\
5&224&0&165&0&182\\
7&313&0&167&0&224\\
11&182&0&173&0&201\\
19&547&0&327&0&295\\
21&15&0&335&0&282\\
23&307&89&341&89&307\\
27&575&145&343&0&313\\
37&94&0&455&0&547\\
43&0&0&911&145&575\\
45&201&0&1359&0&319\\
\bottomrule
\end{tabular}
\end{table}

Both weight functions sum to $T$. For $s\in\{0,1,2\}^{14}$ put
$w(s)=\sum_{x+y=s}p(x)q(y)$. The exact calculation in
Appendix~\ref{collapp} gives
\[
 \Pr(S=S')=\frac{\sum_s w(s)^2}{T^4}
 =\frac{6\,800\,387\,215\,773\,885\,536}{T^4}
 < 2^{-14\cdot1.42974}.
\]
This proves the first assertion of Proposition~\ref{collision}.
The input laws need not be uniform on their supports and the sum need
not be injective.

\subsection{Orthogonal sign directions}

For many senders we compute in nats until the last estimate.
A single common sign can correlate all the bits of a word.
By assigning different orthogonal directions to the senders we make
the resulting oscillatory factors independent under a comparison
Gaussian measure.

Suppose first that a $t$-by-$t$ sign matrix $H$ satisfies
$HH^{\mathsf T}=tI$. Fix $s>0$, set $m=(1+s)^{-1/2}$ and use block
length $t$. Take independent fair signs $D_i$ and independent signs
$E_{ij}$ of mean $m$, all mutually independent. Set
$X_{ij}=(1+D_iH_{ij}E_{ij})/2$. By Fourier orthogonality on
$\mathbb Z^t$, with half-angles $x_j$, the collision probability is
\[
 \pi^{-t}\int_{[-\pi/2,\pi/2]^t}
   \prod_i\left|\E\exp\!\left(\mathrm iD_i
        \sum_j H_{ij}E_{ij}x_j\right)\right|^2\,dx .
\]
Indeed integration of the characteristic function of $S-S'$ kills
every nonzero difference. Averaging over $D_i$ takes the real part
of $\prod_j(\cos x_j+\mathrm i mH_{ij}\sin x_j)$. Put
$y_j=\arctan(m\tan x_j)$. Each factor has argument $H_{ij}y_j$ and
squared modulus $(1+s\sin^2 y_j)^{-1}$. Since
$dx_j/dy_j=1/[m(1+s\sin^2 y_j)]$, the probability becomes
\begin{equation}\label{int}
 \left(\frac{\sqrt{1+s}}{\pi}\right)^t
 \int_{[-\pi/2,\pi/2]^t} F_H(y)
    \prod_j(1+s\sin^2 y_j)^{-t-1}\,dy,\qquad
 F_H(y)=\prod_i\cos^2((Hy)_i).
\end{equation}

\paragraph{Bounding the large angles.}
Fix $0<b<s$. For some $\epsilon,c>0$,
$\ln(1+s\sin^2 y)\ge by^2$ for $|y|\le\epsilon$ by Taylor expansion,
and the same logarithm is at least $c$ for
$\epsilon\le |y|\le\pi/2$. Partition the integral by the set $D$
of coordinates with $|y_j|>\epsilon$ and write
\[
 J_D=\int_{\R^{D^c}}e^{-bt\sum_{j\notin D}y_j^2}
               F_H(y)\big|_{y_D=0}\,dy_{D^c}.
\]
Extending the Gaussian bounds in the other coordinates to $\R$
gives a contribution at most $(\pi e^{-ct})^{|D|}J_D$.
Indeed $F_H$ has nonnegative Fourier coefficients since
$\cos^2 w=(2+e^{2\mathrm iw}+e^{-2\mathrm iw})/4$.
Integration against each normalized Gaussian multiplies a frequency
$k$ by $e^{-k^2/(4bt)}$, preserving nonnegativity. The resulting
polynomial in $y_D$ is therefore largest at zero.

For $j\notin D$ integrate all coordinates outside $D$ except $j$,
omitting also its Gaussian weight. This leaves a nonnegative
trigonometric polynomial $g(y_j)$ with nonnegative coefficients
and frequencies of absolute value at most $2t$. Hence
$g(0)=J_{D\cup\{j\}}$ and $|g'|\le2t g(0)$.
On $|y_j|\le1/(4t)$ we have $g(y_j)\ge g(0)/2$ and the remaining
Gaussian weight is at least $e^{-b/16}$. Thus
$J_{D\cup\{j\}}\le4te^{b/16}J_D$. Summing over $D$ bounds the
integral in \eqref{int} by
\[
 J_\varnothing(1+4\pi te^{b/16-ct})^t .
\]
For $J_\varnothing$ the normalized Gaussian has covariance $I/(2bt)$,
so the coordinates of $Hy$ are independent normals of variance
$1/(2b)$. Consequently
\[
 J_\varnothing=\left(\frac{\pi}{bt}\right)^{t/2}
   \left(\frac{1+e^{-1/b}}{2}\right)^t .
\]
Taking negative log probabilities per coordinate, letting $t$ tend
to infinity through the available orders, and then taking $b\uparrow s$
gives, in bits,
\begin{equation}\label{hadbound}
 \liminf\left(\Lambda_t(2)-\tfrac12\log(\pi t)\right)
 \ge-\log\!\left(\sqrt{\frac{1+s}{s}}\;\frac{1+e^{-1/s}}2\right).
\end{equation}

\paragraph{All sender counts.}
Tensor products give orders $2^a12^b$ for nonnegative integers $a,b$.
At order two use $(1,1),(1,-1)$ as rows. At order twelve take the
first row and column all $+1$ and index the other square modulo $11$.
The entry is $+1$ when $j-i\in\{1,3,4,5,9\}$ and $-1$ otherwise.
Each of the ten nonzero differences occurs twice among ordered pairs
in this set (the successive rows of positive differences modulo $11$
are $\{9,8,7,3\},\{2,10,9,5\},\{3,1,10,6\},\{4,2,1,7\},
\{8,6,5,4\}$). Thus two noninitial rows differ in six places,
as does each from the first.

Since $\log12$ is irrational, for any $\epsilon>0$ finitely many
nonnegative multiples form an $\epsilon$-net from below modulo one:
pigeonholing gives a positive multiple within $\epsilon$ of an integer,
and successive multiples of it go around the circle in steps of that
size in one direction. For large $t$ choose $b$ from this finite set
of indices and then $a\ge0$ so $2^{-\epsilon}t<2^a12^b\le t$.
Silence extra senders; the loss in the comparison term of
\eqref{hadbound} is at most $\epsilon/2$. Letting $\epsilon$ decrease
to zero proves \eqref{hadbound} along all integers.

At $s=4/5$ we obtain from \eqref{sandwich}
\[
 \limsup_{t\to\infty}(h_t-\Lambda_t(2))
 \le\tfrac12\log(e/2)+\log\!\left(\tfrac34(1+e^{-5/4})\right)<0.170 .
\]
For the last comparison, $e^{-5/4}<0.28651$ by summing the positive
series for $e^{5/4}$ through degree ten. Use $\ln2>0.69314$ and
$\ln(1-x)\le-x-x^2/2$ with $x=1-\tfrac34(1+0.28651)$.
This completes Proposition~\ref{collision}.

\section{Three senders}\label{threesec}

For three bits the negative log reference mass has only two values,
one for unanimous columns and one for all other columns. The sum of
the three pair products in sign notation has exactly the same level
sets. This permits a direct comparison between a real exponential
moment controlled by unique decoding and a complex one controlled by
a two-by-two matrix.

\begin{lemma}[Rectangle estimate]\label{rect}
Suppose $F$ is entire and $r,s>0$. On the two vertical edges
of $|\Re z|\le r$, $|\Im z|\le s$, suppose $|F(z)|\le2^A$;
on the horizontal edges suppose
$|F(z)|\le2^{A-B\cos(\pi\Re z/(2r))}$, where $B>0$. Then
$|F(0)|\le 2^{A-B/\cosh(\pi s/(2r))}$.
\end{lemma}
\begin{proof}
The function
$F(z)\,2^{-A+B\cos(\pi z/(2r))/\cosh(\pi s/(2r))}$
has modulus at most one on the boundary by
$\Re\cos(u+\mathrm iv)=\cos u\cosh v$. Apply the maximum modulus
principle and evaluate at zero.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{three}]
Take uniquely decodable books $A,B,C$ in nonincreasing order of size.
Let $R=n^{-1}\log(|A||B||C|)$ and $\delta=h_3-R\ge0$.
Use signs $(-1)^{\rm bit}$ and let $X,Y,Z$ be independent uniform
words from the three books in sign notation. For a column $(x,y,z)$
with $k$ negative signs,
\[
 -\log p_3(k)=h_3+\tfrac14(\log3)(xy+xz+yz),
\]
since the pair sum is $3$ or $-1$. Complementing any sender preserves
injectivity: a collision after a flip would give one before it by
interchanging the two competing words of the flipped sender.
For every pattern of flips, the expected mass under $p_3^{\otimes n}$
of the received count vector is therefore at most $2^{-nR}$, since
the outputs are distinct. In particular,
\[
 \E\exp\!\left[-\frac{\ln3}{4}\sum_j(X_jY_j+X_jZ_j+Y_jZ_j)\right]
 \le 2^{n\delta}
\]
holds with either sign of each word. Average over both choices of
sign for $Z$ and use convexity of the exponential, eliminating the
terms involving $Z$. Negating $Y$ gives the reverse exponent. Thus
\[
 F(z)=\E\exp\!\left(z\sum_j X_jY_j\right)
\]
is bounded by $2^{n\delta}$ at $z=\pm(\ln3)/4$. By convexity on
the real axis, $|F(z)|\le F(\Re z)$ and $\ln3>1$, this bounds its
modulus throughout $|\Re z|\le1/4$.

For signs $x,y$ set $K(z)_{xy}=e^{zxy}$. Its orthonormal eigenbasis
consists of the normalized vectors $(1,\pm1)$, with eigenvalues
$2\cosh z,2\sinh z$. At $z=u\pm\mathrm i\pi/4$ both moduli are
$\sqrt{2\cosh(2u)}$. The tensor products of these eigenvectors are
again an orthonormal basis, so $\norm{K(z)^{\otimes n}}=\norm{K(z)}^n$
in operator norm. Apply the matrix to the two probability vectors of
$X,Y$, of Euclidean norms $|A|^{-1/2},|B|^{-1/2}$. Using
$|A||B|\ge2^{2nR/3}$ and $\cosh(2u)\le e^{2u^2}$ by the series gives
\[
 |F(z)|\le\frac{\norm{K(z)}^n}{\sqrt{|A||B|}}
 \le 2^{n(\delta/3-\beta+u^2/\ln2)},\qquad
 \beta=h_3/3-1/2=\tfrac14\log(4/3).
\]
For $|u|\le1/4$, concavity of sine gives
$\sin(\pi|u|)\ge2\sqrt2|u|$, so
$\cos(2\pi u)\le1-16u^2$. Since
$\beta\ln2>1/16$ by integrating $1/x$ from $1$ to $4/3$, the exponent
is at most $n(\delta-\beta\cos(2\pi u))$.
Lemma~\ref{rect} with $r=1/4$, $s=\pi/4$ and $F(0)=1$ yields
$\delta\ge\beta/\cosh(\pi^2/2)$.

Finally $3^{53}>2^{84}$ and $3^5<2^8$ give $h_3<96/53$ and
$\beta>1/10$. Since $\pi^2/2<5$ and $e^5<149$ (sum through degree
$15$, then bound the tail from degree $16$ by a geometric series
of ratio $5/17$), we have $\cosh(\pi^2/2)<75$. Thus
$R\le h_3-\beta/\cosh(\pi^2/2)<96/53-1/750<1.810$.
\end{proof}

\section{Open problems}

For identically distributed words, does the uniform law maximize
$H_\alpha(S)$ when $1<\alpha<2$, as conjectured in \cite{Gu}?
For unrestricted input laws, what is the exact value of
$\Lambda_2(2)$? At order infinity, is $\Lambda_2(\infty)=C_0(2)$?
By Theorem~\ref{lists} the latter asks precisely whether any fixed
list size improves the asymptotic rate. Finally, does $h_t-C_0(t)$
converge as $t$ grows, and if so to what value?

\appendix
\section{A finite residual bound}\label{resapp}

For $W=2j+1-t$ with probability $2^{1-t}\binom{t-1}j$,
\[
 2r_t(W)=t\bigl(\ln(j+1)-\ln(t-j)\bigr)-2W.
\]
We give the exact integer comparison for Lemma~\ref{res}. For
$m=2^k y$, $1\le y<2$, write
$\ln m=2k\artanh(1/3)+2\artanh((y-1)/(y+1))$.
Each series $2\artanh x$ through degree $31$ has remainder at most
$2\cdot3^{-33}/(33(1-1/9))$ for $0\le x\le1/3$. Since $k\le7$
and $D=10^{10}$, flooring the scaled approximation gives an integer
within two units of $D\ln m$. Thus $|e|+4t$ below bounds
$2D|r_t(W)|$. The last comparison sums the squared bounds with
their full binomial multiplicities. It holds at each of the $147$
integers in the range.

\begingroup\small
\begin{verbatim}
from fractions import Fraction as F
from math import comb
D = 10**10
def logm(m):
    k = m.bit_length() - 1
    def a(x):
        return sum(2*x**j/j for j in range(1,32,2))
    return int(D*(k*a(F(1,3)) + a(F(m-2**k,m+2**k))))
L = [0] + [logm(m) for m in range(1,150)]
for t in range(3,150):
    total = 0
    for j in range(t):
        e = t*(L[j+1]-L[t-j]) - 2*D*(2*j+1-t)
        total += comb(t-1,j)*(abs(e)+4*t)**2
    assert 16*total < 2**(t-1)*(2*D)**2
\end{verbatim}
\endgroup

\section{Exact verification of the collision example}\label{collapp}

Starting at each representative in Table~\ref{weights}, repeatedly
apply all four generators to previously unseen words. Each step
adjoins an orbit element. Termination holds because the cube is finite.
The final set is closed under each generator and hence its inverse,
since the generators are finite permutations. These sets are
pairwise disjoint and have total size $2^{14}$. The two resulting
weight functions have $7\,984$ nonzero entries each.

Map $x$ to $\sum_i3^i x_i$. Adding two such indices causes no
ternary carry, so the resulting index determines the sum vector.
Accumulate the product of weights once for each ordered pair of
positive weight, then sum the squares of the array entries. Each
entry is at most $T^2<2^{64}$; the squares and final comparisons use
unbounded integers. The last inequality is the collision comparison
raised to the power $50\,000$, since $1.42974=71\,487/50\,000$.

\begingroup\small
\begin{verbatim}
from array import array

# Least representative, first weight, second weight.
table = [
    (0,319,0),    (1,282,0),    (3,295,0),    (5,224,0),
    (7,313,0),    (11,182,0),   (19,547,0),   (21,15,0),
    (23,307,89),  (27,575,145), (37,94,0),    (43,0,0),
    (45,201,0),   (85,0,15),    (133,0,0),    (149,0,94),
    (165,0,182),  (167,0,224),  (173,0,201),  (327,0,295),
    (335,0,282),  (341,89,307), (343,0,313),  (455,0,547),
    (911,145,575), (1359,0,319)]
T = 1638768
bits = range(14)
ALL = 2**14 - 1
squares = {i*i % 13 for i in range(1,13)}
flip = sum(1 << i for i in range(1,13) if i not in squares)
def perm(x, permute):
    return sum(((x >> i) & 1) << permute(i) for i in bits)
def inverse(i):
    return 13-i if i in (0,13) else pow(i,-1,13)
def images(x):
    yield (x & 8192) | ((x << 1) & 8191) | ((x >> 12) & 1)
    yield perm(x,lambda i: (4*i)%13 if i < 13 else 13)
    yield perm(x ^ flip,inverse)
    yield x ^ ALL

def ternary(x):
    return sum(3**i for i in bits if (x >> i) & 1)

weights = {}
for rep,p,q in table:
    orbit = {rep}
    todo = [rep]
    while todo:
        for y in images(todo.pop()):
            if y not in orbit:
                orbit.add(y)
                todo.append(y)
    assert min(orbit) == rep and orbit.isdisjoint(weights)
    weights.update((x,(p,q)) for x in orbit)
assert len(weights) == 2**14
P = [(ternary(x),p) for x,(p,q) in weights.items() if p]
Q = [(ternary(x),q) for x,(p,q) in weights.items() if q]
assert sum(p for x,p in P) == sum(q for y,q in Q) == T

mass = array("Q",[0]) * 3**14
for x,p in P:
    for y,q in Q:
        mass[x+y] += p*q
assert sum(mass) == T**2
N = sum(r*r for r in mass)
assert N == 6800387215773885536
assert (N**50000 << (14*71487)) < T**200000
print(len(weights),len(P),len(Q),N)
\end{verbatim}
\endgroup

\end{document}